\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[letterpaper,textwidth=5.88in,textheight=8.65in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,60,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Undecidability for commutative DG algebras and smooth affine hypersurfaces},pdfauthor={Shiyuan Liang}}
\usepackage{enumitem}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\D}{\mathcal D}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\thick}{\operatorname{thick}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\tor}{\otimes^{\mathbf L}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\taglink}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{#1}}
\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks[2]
\begin{document}
\title[Commutative DG algebras and affine hypersurfaces]{Undecidability for commutative DG algebras\\ and smooth affine hypersurfaces}
\author{Shiyuan Liang}
\email{liangshiyuan25@mails.ucas.ac.cn}
\begin{abstract}
Over the integers and every computable field, stable tame isomorphism, quasi-isomorphism and derived Morita equivalence are undecidable for DG algebras free as graded-commutative algebras on finitely many generators. We fix the target and vary a single monomial in $de=G$, where $|e|=-1$ and all other generators are closed. The construction gives smooth rational affine hypersurfaces whose isomorphism problem remains undecidable after taking products with affine spaces. Stable tame isomorphism is computably enumerable complete even among acyclic algebras. Over $\Z$ and every computable field of characteristic zero, we construct a single target for which neither the positive nor the negative instances of quasi-isomorphism or derived equivalence are computably enumerable. Over a finite field all three problems are computably enumerable complete on the decidable class of strictly graded-commutative inputs with cohomology concentrated in degree zero.
\end{abstract}
\maketitle
\raggedbottom

\section{Introduction}

In Problem~5.16 of the $K3$ problem list \cite{K3}, Lipshitz asks whether one can decide stable tame isomorphism, quasi-isomorphism and derived Morita equivalence for DG algebras free as graded algebras on finitely many homogeneous generators. Manolescu and Rozenblyum \cite{MR} proved undecidability for free associative algebras. See also Rivera \cite{Rivera} for the two homological comparisons. We prove that all three problems for free graded-commutative algebras are undecidable over $\Z$ and over every computable field, even with one algebra fixed.

The three problems differ in what one can certify by a finite calculation. A stable tame isomorphism can be exhibited by a finite sequence of stabilizations and changes of generators. Over $\Z$ and every computable field of characteristic zero, the other two problems admit a common target for which neither the positive nor the negative instances can be enumerated.

Let $R$ be $\Z$ or a field. We use cohomological degrees and allow arbitrary integer gradings. A free presentation specifies the generators of the graded algebra and their differentials. For homogeneous elements we impose $ab=(-1)^{|a||b|}ba$. In the \emph{strict} convention we also require that odd elements square to zero \cite[Definition 22.3.3]{Stacks}. The two conventions differ over $\Z$ and in characteristic two. Unless specified otherwise, our results hold both in the strict convention and under the sign rule alone.

An elementary change sends a generator $v$ to $cv+g$, where $c\in R^\times$ and $g$ is homogeneous of degree $|v|$ in the remaining generators, which it fixes. A tame isomorphism is a composition of elementary changes and renamings which intertwines the differentials. A stabilization freely adjoins two generators $a,b$ with $da=b$ and $db=0$. Two presentations are stably tamely isomorphic if they become tamely isomorphic after finitely many stabilizations on either side.

Write $\D(A)$ for the unbounded derived category of DG modules and $\Perf(A)=\thick(A)$ for the perfect category. We consider exact equivalences of abstract triangulated categories, without assuming $R$-linearity or a lift to DG categories.

A set is computably enumerable (c.e.) if an algorithm lists its elements. It is co-c.e.\ if its complement is c.e. Fix a c.e.\ set $K\subset\N$ complete under computable many-one reductions, where $0\in\N$. A computable ring has effective arithmetic and decidable equality. Our families have integral coefficients. Over a field without specified algorithms for its arithmetic the reductions concern the integer indices of these families.

\begin{main}\label{thm:main}
There is an integral polynomial $G_*$ in a fixed list $\mathbf a$ of variables containing $h,y_1,\xi_1$ with the following property. Put $G_n=G_*+hy_1\xi_1^n$. For $i=n,*$ freely adjoin $e$ to $R[\mathbf a]$ and set
\[
 A_i=R[\mathbf a]\langle e\rangle,\qquad
 |\mathbf a|=0,\quad |e|=-1,\quad d\mathbf a=0,\quad de=G_i .
\]
Each of the following conditions is equivalent to $n\in K$.
\begin{enumerate}
\item $A_n$ and $A_*$ are tamely isomorphic.
\item $A_n$ and $A_*$ are stably tamely isomorphic.
\item A common graded-commutative DG algebra maps by quasi-isomorphisms to $A_n$ and $A_*$.
\item There is a zigzag of quasi-isomorphisms between them, even if associative intermediate algebras are allowed.
\item $\D(A_n)\simeq\D(A_*)$.
\item $\Perf(A_n)\simeq\Perf(A_*)$.
\end{enumerate}
In the strict convention the projection $A_i\to R[\mathbf a]/(G_i)$ is a quasi-isomorphism.
\end{main}

The ring $H^0(A_i)=R[\mathbf a]/(G_i)$ detects the homological comparisons in this family. Stabilization requires more care. For instance, if $da=b$ with $|a|=0$ in characteristic $p>0$, the free pair has a nonconstant cohomology class $[a^p]$. Consider the quotient by the differential ideal generated by all homogeneous elements of nonzero degree. On $A_i$ it is again $R[\mathbf a]/(G_i)$, and a stabilization can adjoin a polynomial variable to this quotient. This accounts for the polynomial extensions in the following theorem.

For a field $k$ write $E_{i,k}=k[\mathbf a]/(G_i)$. An elementary translation adds to one variable a polynomial in the others.

\begin{main}\label{thm:geo}
Over every field $k$, the hypersurfaces $G_i=0$ are smooth and rational. Each is isomorphic to the complement of a smooth geometrically integral hypersurface in affine space. If $n\in K$, a product of elementary translations over $\Z$ carries $G_n$ to $G_*$. If $n\notin K$, then
\[
 E_{n,k}[\mathbf w]\not\cong E_{*,k}[\mathbf w']
\]
as abstract rings for any two finite lists of indeterminates $\mathbf w,\mathbf w'$.
\end{main}

Poonen \cite[\S\S12.3, 13.1]{Poonen} records Totaro's question on isomorphism of varieties over $\Q$ and the corresponding problems for finitely generated commutative rings and algebras. Theorem~\ref{thm:geo} gives undecidability already for a fixed smooth affine target. Over finite fields the comparison concerns affine schemes. The proposed solution in \cite[case (b), Theorem 2]{Aletheia} uses the Koszul resolution of a complete intersection and assumes undecidability of isomorphism for complete intersections. Theorem~\ref{thm:geo} supplies this input for smooth hypersurfaces.

Kim and Roush \cite{KR} obtained conditional undecidability results for forms over polynomial rings, modules and affine varieties. Their hypothesis concerns units in quaternion rings. For our quaternion algebra we only need constancy of units in one central variable and lifts of certain elementary matrices. Both follow from the presentation. Theorem~\ref{thm:forms} gives an unconditional result for quadratic forms with a prescribed degenerate fiber.

The Laurent monomials $x^a$ in the construction retain their integer exponents over every field. The change $x_i\mapsto x_ix_j$ adds $a_i$ to $a_j$. Summing coefficients along suitable orbits also allows us to record $a_ia_j$ in a new position. This gives the same family of hypersurfaces in every characteristic.

The homological comparisons in Theorem~\ref{thm:main} become automatic for acyclic algebras. Indeed, if $A$ and $B$ are acyclic, the projections from $A\times B$ to both factors are quasi-isomorphisms. In the acyclic family below the divergence of the differential records the principal ideal $(G_i)$, even after stabilization.

\begin{main}\label{thm:acyclic}
Over $\Z$ and every computable field, tame and stable tame isomorphism are c.e.-complete even on a family of acyclic algebras with one endpoint fixed. In the strict convention all members of this family are isomorphic as DG algebras.
\end{main}

In characteristic zero there is a second way to read an exponent. The Euler operator $x_i\partial_{x_i}$ acts on $x^a$ by the scalar $a_i$. We use these eigenvalues to construct a projection $V_r\to C$ which is a quasi-isomorphism precisely when $r\notin K$. Pairing this projection with the family in Theorem~\ref{thm:main} lets us impose the conditions $n\in K$ and $r\notin K$ simultaneously.

\begin{main}\label{thm:fixed}
Let $R=\Z$ or let $R$ be a computable field of characteristic zero. There are a fixed DG algebra $Y$ and a computable family $X_{n,r}$, with generators in degrees $-1,0,1$, such that for each of the four comparisons $\sim$ in Theorem~\ref{thm:main}\textup{(iii)--(vi)},
\[
 X_{n,r}\sim Y\quad\Longleftrightarrow\quad n\in K\ \text{and}\ r\notin K .
\]
For each comparison the set of inputs equivalent to $Y$ is neither c.e.\ nor co-c.e. The set of pairs $(n,r)$ giving equivalence is complete among differences of two c.e.\ sets. For strict algebras generated in degrees $0,1$, there is a fixed target for which the positive instances are not c.e.
\end{main}

To see why polynomial extensions occur again, write
\[
 X_{n,r}=A_n\otimes_R V_r,\qquad Y=A_*\otimes_R C .
\]
Over a characteristic-zero field $k$ the second factors contribute the same polynomial ring in degree zero. Thus
\[
 H^0(X_{n,r})=E_{n,k}[t_1,\ldots,t_m],\qquad
 H^0(Y)=E_{*,k}[t_1,\ldots,t_m].
\]
Over $\Z$ these formulas hold after tensoring with $\Q$. An abstract isomorphism need not preserve the ideal $(t_1,\ldots,t_m)$, so one cannot simply set the new variables equal to zero. Theorem~\ref{thm:geo} forces $n\in K$ directly from the isomorphism of the polynomial extensions. The index $r$ is detected in higher cohomology. When $r\in K$, infinitely many monomial weights contribute to a single degree. They give a non-finitely generated ideal in the endomorphism ring of a perfect object, after rationalization in the integral case.

The strict examples in degrees $0,1$ are $V_r$ and $C$ themselves. Corollary~\ref{cor:period} gives the full criterion of Theorem~\ref{thm:fixed} without degree-zero generators. The differential $dx=x\theta$ in the Euler construction uses $x$ itself. If each differential involves only earlier generators in some ordering, the commutative quasi-isomorphism problem over a computable field of characteristic zero is c.e.-complete by Proposition~\ref{prop:tri}.

In characteristic $p>0$ the Euler eigenvalues determine exponents only modulo $p$. The same phenomenon gives a finiteness property. The $p$th powers of even generators are cycles, and a strict free algebra on finitely many generators is finite over the ring they generate.

\begin{main}\label{thm:finite}
Over a finite field, in the strict convention, one can decide whether $H^j(A)=0$ for all $j\ne0$. On the class of inputs satisfying this condition all six comparisons of Theorem~\ref{thm:main} are c.e.-complete.
\end{main}

\section{Integer exponents in Laurent polynomials}\label{sec:exp}

For a commutative ring $R$, put $B_R=R[x_1^{\pm1},\ldots,x_q^{\pm1}]$ and $B=B_{\Z}$. Write $x^a=\prod_i x_i^{a_i}$ for $a\in\Z^q$. The automorphism $S_{ij}$ sends $x_i$ to $x_ix_j$ and fixes all other variables, where $i\ne j$. Thus
\[
 S_{ij}(x^a)=x^{a+a_i e_j}.
\]
A Laurent polynomial $P$ satisfies $S_{ij}P=P$ precisely when $a_i=0$ on its support. Indeed, each monomial with $a_i\ne0$ has infinite orbit, whereas $P$ has finite support.

We can also put the product of two exponents in a new position. Choose distinct $h,k$ and take $i,j$ outside $\{h,k\}$, possibly with $i=j$.
\begin{lemma}\label{lem:product}
Let $P=\sum_a c_ax^a$ and $P'$ have support in $a_h=0$. There exists $V\in B_R$ with
\[
 S_{ih}P-P'=(x_h^{-1}S_{jk}-1)V
\]
if and only if $P'=\sum_a c_ax^{a+a_ia_je_k}$.
\end{lemma}
\begin{proof}
The operator $x_h^{-1}S_{jk}$ permutes monomials by $T(a)=a-e_h+a_je_k$. Each orbit meets $a_h=0$ exactly once. The image of $T-1$ on finite sums consists of the sums whose coefficients add to zero on each orbit. Indeed, the difference between any monomial and its representative is a finite telescoping sum of consecutive differences. The representative of $a+a_ie_h$ is
\[
 T^{a_i}(a+a_ie_h)=a+a_ia_je_k.
\]
Comparing orbit sums gives the formula, also when $a_i<0$.
\end{proof}

Put $\omega_n=x_1^n$ and $\omega_*=0$.
\begin{proposition}\label{prop:linear}
There are fixed integers $q,m,l$, automorphisms $\tau_i$ of $B$ equal to the identity or a shear $S_{ab}$, and $b_{\lambda it}\in B$ such that the system
\begin{equation}\label{eq:linear}
\begin{aligned}
 P_{i1}&=\tau_i(P_{i0}) &&(1\le i\le m),\\
 \sum_{i=1}^m\sum_{t=0}^1 b_{\lambda it}P_{it}
   &=\delta_{\lambda1}\omega &&(1\le\lambda\le l)
\end{aligned}
\end{equation}
with $\omega=\omega_n$ has a solution in $B_R$ for a nonzero commutative ring $R$ if and only if $n\in K$. In that case it has a solution in $B$.
\end{proposition}
\begin{proof}
By the Davis--Putnam--Robinson--Matiyasevich theorem \cite{Mat}, there is a polynomial $p$ over $\Z$ such that
\[
 n\in K\quad\Longleftrightarrow\quad
 p(n,a_2,\ldots,a_s)=0\quad\text{for some }a_2,\ldots,a_s\in\Z.
\]
One passes from nonnegative witnesses to integer witnesses by sums of four squares. Fix a computation of $p$ by constants, additions and products. Reserve the first $s$ positions for the inputs, a new position $k$ for each successive result and a further position $h$ for Lemma~\ref{lem:product}. This determines $q$.

Take an unknown $P^{(0)}$ with only its first $s$ exponents allowed to be nonzero. Impose this restriction by the invariance tests and require
\begin{equation}\label{eq:input}
 P^{(0)}+\sum_{j=2}^s(x_j-1)Z_j=\omega.
\end{equation}
Pass from each stage polynomial $P$ to the next $P'$ by the appropriate equation
\[
 P'=x_k^c P,\qquad P'=S_{ik}S_{jk}P,\qquad
 S_{ih}P-P'=(x_h^{-1}S_{jk}-1)V.
\]
These operations put $c$, $a_i+a_j$ and $a_ia_j$, respectively, in position $k$. Require exponent $h$ to vanish at every stage, leaving the auxiliary $V$ unrestricted. At the final stage require the output exponent to vanish.

Each stage retains the input exponents, so distinct input monomials never coalesce. Every exponent tuple in the initial support must therefore be a zero of $p$. Setting $x_j=1$ for $j\ge2$ in \eqref{eq:input} gives coefficient $1$ at $x_1^n$. At least one tuple has first coordinate $n$. Conversely an integer witness gives the single monomial $x_1^n\prod_{j=2}^s x_j^{a_j}$. Its difference from $x_1^n$ belongs to $(x_2-1,\ldots,x_s-1)$ in $B$. Lemma~\ref{lem:product} provides integral solutions at all product steps.

Give each unknown an identity pair and each occurrence of a shear its own pair, with the first entry equated to the original unknown. Introducing an intermediate variable for a composite leaves only linear relations over $B$. Number \eqref{eq:input} first to obtain \eqref{eq:linear}.
\end{proof}

\section{Two evaluations of a unit}

A diagram of finite modules will impose the equations $P_{i1}=\tau_i(P_{i0})$ on its isomorphisms. The two evaluations must agree on scalars, although the off-diagonal entries of the matrices are related by $\tau_i$.

Set
\[
 P_0=\Z[s,t,t^{-1},\rho_1,\ldots,\rho_q],\qquad
 L_0=P_0[u]/(u^2-u-s),\qquad \sigma(u)=1-u,
\]
where $\sigma$ fixes $P_0$. Define the associative algebra
\[
 Q_0=L_0\oplus L_0j,\qquad j^2=t,\qquad ja=\sigma(a)j\quad(a\in L_0).
\]
The rules are compatible since $\sigma^2=1$ and $\sigma(t)=t$. Multiplying $a+bj$ by $\sigma(a)-bj$ in either order gives $a\sigma(a)-tb\sigma(b)$. For
\[
 U_\nu=1+(\rho_\nu-1)(1-u),\qquad H=1+(1-u)j
\]
these norms are $\rho_\nu-s(\rho_\nu-1)^2$ and $1+st$. Invert their product in $P_0$ to obtain $P$, and put $Q=P\otimes_{P_0}Q_0$. The elements $U_\nu,H$ are units in $Q$.

The map $\epsilon:P\to B$ given by $(s,t,\rho_\nu)\mapsto(0,1,x_\nu)$ is onto since the inverted product maps to $x_1\cdots x_q$. It extends to a surjection
\[
 \epsilon_Q:Q\longrightarrow\Mat_2(B),\qquad
 u\longmapsto\begin{pmatrix}0&0\\0&1\end{pmatrix},\qquad
 j\longmapsto\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Indeed the images of $1,u,j,uj$ span the four matrix units. A subscript $k$ on an integral algebra or module denotes extension of scalars to $k$.

\begin{lemma}\label{lem:units}
For a field $k$ and a central indeterminate $r$, one has $Q_k[r]^\times=Q_k^\times$. Every matrix $I_2+bE_{12}$ with $b\in B$ lifts to a unit of $Q$.
\end{lemma}
\begin{proof}
Over $k$, eliminating $s$ identifies $(Q_0)_k$ with the skew Laurent ring
\[
 k[\rho_1,\ldots,\rho_q,u][J^{\pm1};\sigma],
 \qquad j=J,\quad t=J^2,\quad s=u^2-u.
\]
Here $Ja=\sigma(a)J$ for coefficients $a$. The two summands of $(Q_0)_k$ give the even and odd powers of $J$. The leading coefficient of a product with leading terms $aJ^d,bJ^e$ is $a\sigma^d(b)\ne0$. Localization preserves this property since each inverted factor has nonzero specialization under $\epsilon$. Degrees of nonzero polynomials in $r$ therefore add under multiplication. A unit has degree zero.

We have $\epsilon_Q(U_\nu)=\operatorname{diag}(x_\nu,1)$ and $\epsilon_Q(H)=I_2+E_{12}$. Conjugating $H$ by $\prod_\nu U_\nu^{a_\nu}$ gives an upper entry $x^a$. Products and inverses add and negate these entries.
\end{proof}

Define $\pi_{i0},\pi_{i1}:P[r]\to B$ and their matrix versions on $Q[r]$ by
\[
 \pi_{i0}(a)=\epsilon(a(0)),\qquad
 \pi_{i1}(a)=\tau_i\epsilon(a(1)),\qquad
 \pi^Q_{i0}(a)=\epsilon_Q(a(0)),\qquad
 \pi^Q_{i1}(a)=\tau_i\epsilon_Q(a(1)).
\]
Here $\tau_i$ acts entrywise. The scalar pair is onto $B^2$ by linear interpolation. For a unit $a\in Q_k[r]^\times$, Lemma~\ref{lem:units} gives
\begin{equation}\label{eq:two}
 \pi^Q_{i1}(a)=\tau_i\big(\pi^Q_{i0}(a)\big).
\end{equation}

We need a polynomial ring $S$ over which all the vertex modules are finite. Start with the surjection
\[
 S_0=\Z[\xi_1,\ldots,\xi_q,\xi'_1,\ldots,\xi'_q]\longrightarrow B,\qquad
 (\xi_\nu,\xi'_\nu)\longmapsto(x_\nu,x_\nu^{-1}).
\]
For each $i$, interpolation gives $\lambda_i:S_0\to P[r]$ realizing this same map at both evaluations. Choose integral algebra generators $a_1,\ldots,a_d$ of $P[r]$, including the inverses in its presentation. Lift $\pi_{it}(a_j)$ to $b_{ijt}\in S_0$. Put $S=S_0[d_1,\ldots,d_d]$ and extend $\lambda_i$ to $\iota_i:S\to P[r]$ by
\[
 \iota_i(d_j)=(a_j-\lambda_i(b_{ij0}))(a_j-\lambda_i(b_{ij1})).
\]
Both composites $\pi_{it}\iota_i$ equal the surjection $\epsilon_S:S\to B$ sending each $d_j$ to zero.

Each $a_j$ satisfies the monic relation $(U_j-b_{ij0})(U_j-b_{ij1})-d_j=0$. The quotient of $S[\mathbf U]$ by these relations is free on the square-free monomials in $\mathbf U$. Add the original relations of the $a_j$ and the expressions of all the scalar variables in terms of $\mathbf U$. Eliminating the scalar variables recovers $P[r]$. Multiplying the added relations by the square-free basis and reducing by monic division gives a finite module presentation. Thus $Q[r]$, free of rank four over $P[r]$, has an effective finite $S$-presentation for each $i$.

For $\omega\in B$ consider the diagram $\mathcal M(\omega)$ with vertices
\[
 T_i=Q[r],\qquad V_{it}=B^2,\qquad U=B,\qquad
 W=B\oplus B^{2m}\quad(1\le i\le m,\ t=0,1).
\]
The scalar action is through $\iota_i$ on $T_i$ and $\epsilon_S$ elsewhere. Put loops on $T_i$ given by right multiplication by a fixed finite list of integral algebra generators of $Q[r]$. The remaining arrows are
\[
\begin{aligned}
 T_i&\longrightarrow V_{it}, &a&\longmapsto \pi^Q_{it}(a)e_1,\\
 U&\longrightarrow V_{it}, &c&\longmapsto (c,0)^{\mathsf T},\\
 V_{it}&\longrightarrow U, &(v_1,v_2)^{\mathsf T}&\longmapsto v_2,\\
 W&\longrightarrow V_{it}, &w&\longmapsto (w_{it},w_0)^{\mathsf T},\\
 \ell_{\lambda,\omega}:W&\longrightarrow U, &w&\longmapsto
 \sum_{i,t} b_{\lambda it}w_{it}+\delta_{\lambda1}\omega w_0 .
\end{aligned}
\]
The scalar identities ensure that all the arrows are $S$-linear.

\begin{proposition}\label{prop:diagram}
If $n\in K$, then $\mathcal M(\omega_n)\cong\mathcal M(0)$ over $S$. Conversely, an isomorphism of the labeled diagrams over $S_k$ for any one field $k$ implies $n\in K$.
\end{proposition}
\begin{proof}
Consider an isomorphism from $\mathcal M(\omega_n)_k$ to $\mathcal M(0)_k$. On $T_i$ it commutes with all right multiplications, so it is left multiplication by a unit $a_i$, its value at $1$. The first-column map is onto. It forces the map on $V_{it}$ to be $\pi^Q_{it}(a_i)$. On $U$ the isomorphism is multiplication by a unit $c\in B_k^\times$. The inclusion and projection at $V_{it}$ and \eqref{eq:two} give
\[
 \pi^Q_{it}(a_i)=\begin{pmatrix}c&P_{it}\\0&c\end{pmatrix},
 \qquad \tau_i(c)=c,\qquad P_{i1}=\tau_i(P_{i0}).
\]
The arrows from $W$ to the $V_{it}$ determine $w'_0=cw_0$ and $w'_{it}=cw_{it}+P_{it}w_0$. Comparing coefficients of $w_0$ in
$\ell_{\lambda,0}(w')=c\ell_{\lambda,\omega_n}(w)$ gives
\[
 \sum_{i,t} b_{\lambda it}P_{it}=c\delta_{\lambda1}\omega_n .
\]
The entries $P_{it}/c$ satisfy \eqref{eq:linear}. Proposition~\ref{prop:linear} gives $n\in K$.

Conversely, use an integral solution of \eqref{eq:linear} and take $c=1$. Lift $I_2+P_{i0}E_{12}$ by Lemma~\ref{lem:units}. The lifts are independent of $r$, so their second evaluations have upper entries $P_{i1}$. The indicated maps on $U,V_{it},W$ are invertible and respect every arrow.
\end{proof}

\section{Recovering a diagram from a commutative ring}\label{sec:ring}

We encode the vertices and arrows in a square-zero ideal. The labels must be recognizable even after polynomial extension and a change of scalars by an abstract ring isomorphism.

Add a vertex $S$ to $\mathcal M(\omega)$ with loops given by multiplication by the polynomial variables of $S$. For each vertex $V$ take two copies $V^-,V^+$ and an identity arrow $V^-\to V^+$. Replace every original arrow $V\to V'$ by the corresponding map $V^-\to (V')^+$. Thus every arrow has distinct source and target summands.

Let $M$ be the direct sum of the new vertices. List all vertex summands and all graphs of arrows as $L_1,\ldots,L_N\subset M$. Only one graph varies. An isomorphism preserving each submodule identifies the vertices and commutes with the arrows. The identity graphs equate the two maps on each duplicated vertex. Each inclusion splits, since a graph projects isomorphically onto its source. Also $\bigcap_{j\ne i}L_j=0$ for every $i$, since the list contains at least three distinct vertex summands.

Choose $d$ module generators of $M$ over $S$. Put
\[
 p_i=i(d+1),\qquad F_i=S^{p_i},\qquad
 M^+=M\oplus\bigoplus_i F_i,\qquad L_i^+=L_i\oplus\bigoplus_{j\ne i}F_j .
\]
Use the coordinate axes over $S$ to distinguish these submodules. Set
\[
 \Lambda=S[X_1,\ldots,X_N],\quad
 A=\Lambda/(X_iX_j:i\ne j),\quad
 N_\omega=(A\otimes_S M^+)\Big/\sum_i X_i A L_i^+ .
\]
The $S$-module decomposition
\begin{equation}\label{eq:axes}
 N_\omega=M^+\oplus\bigoplus_i X_i(M^+/L_i^+)[X_i]
\end{equation}
follows by separating constant terms and positive powers on each axis. Form the commutative algebra
\[
 C_\omega=A\ltimes N_\omega,\qquad (a,v)(b,w)=(ab,aw+bv).
\]
The vertex modules are torsion-free over $\Z$. The splittings and \eqref{eq:axes} show that $C_\omega$ is flat over $\Z$.

\begin{proposition}\label{prop:ring}
If $n\in K$, then $N_{\omega_n}\cong N_0$ over $\Lambda$ and $C_{\omega_n}\cong C_{\omega_*}$ over $\Z$. Over any field $k$, an abstract ring isomorphism
\[
 (C_{\omega_n})_k[\mathbf w]\cong (C_{\omega_*})_k[\mathbf w']
\]
implies $n\in K$. The presentations of the modules and of the rings can be chosen with fixed sizes and a single varying monomial.
\end{proposition}
\begin{proof}
An integral diagram isomorphism extends by the identity on the distinguished vertex and on all $F_i$. It identifies the submodules $L_i^+$, hence gives both isomorphisms by Proposition~\ref{prop:diagram}.

For the converse write $S'=S_k[\mathbf w]$ and use a prime on the other objects for the same extension. The ring $A'$ embeds in $\prod_i S'[X_i]$. Thus the nilradical of $C'_{\omega_n}$ is $N'_{\omega_n}$. Its square is zero, so its module structure over the reduced quotient is intrinsic. The minimal primes of $A'$ are
\[
 I_i=(X_j:j\ne i).
\]
Indeed each prime contains all but at most one variable $X_j$. Over $\kappa_i=\operatorname{Frac}(S'[X_i])$ the variable $X_i$ becomes a unit, giving
\[
 N'_{\omega_n}\otimes_{A'}\kappa_i
 \cong \kappa_i^{p_i}\oplus ((M'/L_i')\otimes_{S'}\kappa_i).
\]
The dimension belongs to $[p_i,p_i+d]$. These intervals are disjoint, so an isomorphism preserves every label. It therefore preserves the ideals
\[
 (X_i)=\bigcap_{j\ne i} I_j,\qquad J=\sum_i I_i=(X_1,\ldots,X_N).
\]
The quotients by $J$ recover $S'$ and $(M^+)'$. The image of $\operatorname{Ann}_{N'_{\omega_n}}((X_i))$ in $(M^+)'$ is $(L_i^+)'$. Indeed, by \eqref{eq:axes}, the coefficient of $X_i$ in $X_iv$ is the constant part of $v$ modulo $(L_i^+)'$, and every constant in $(L_i^+)'$ is killed by $X_i$. We recover $F_i'=\bigcap_{j\ne i}(L_j^+)'$. Quotienting by the sum of the $F_i'$ gives the labeled summands and graphs in $M'$.

The recovered diagram isomorphism is semilinear for a ring isomorphism $\alpha:S_k[\mathbf w]\to S_k[\mathbf w']$. On the distinguished vertex it has the form $a\mapsto b\alpha(a)$ for a unit $b$. For every polynomial variable $s$ of $S$, its loop gives $b\alpha(s)=bs$. Thus $\alpha$ respects the structure maps from $S$, even if it moves elements of $k$. On every target vertex $V$ defined over $S$, compose with
\[
 V\otimes_S S_k[\mathbf w']\longrightarrow V\otimes_S S_k[\mathbf w],
 \qquad v\otimes a\longmapsto v\otimes\alpha^{-1}(a).
\]
These maps commute with all target arrows. The composite is linear over $S_k[\mathbf w]$. Setting $\mathbf w=0$ gives the diagram isomorphism required in Proposition~\ref{prop:diagram}.

For the presentations, impose the $S$-relations of $M^+$, the relations $X_iX_jM^+=0$ for $i\ne j$ and $X_iL_i^+=0$ on finite generating lists. For $C_\omega$ impose $X_iX_j=0$ for $i\ne j$ in the ring and set all products of module generators equal to zero. A graph is generated by the pairs consisting of a source generator and its image. Only $\ell_{1,\omega}$ on the first basis vector of $W$ varies. If $m_0,m_U$ denote this vector and the generator of the target $U$, the varying relation is
\begin{equation}\label{eq:one}
 X_i(m_0+\gamma m_U)=0,\qquad \gamma=\xi_1^n\ \text{or}\ 0.
\end{equation}
Here $i$ is the label of its graph. This proves the presentation claim.
\end{proof}

For any nonzero computable commutative ring $R$, isomorphism of finitely presented $R$-algebras is c.e.-complete, also after adjoining polynomial variables. An $R$-algebra isomorphism descends to every residue field. For the upper bound enumerate two polynomial maps, expressions in the relation ideals verifying both maps and their composites, and the numbers of additional variables. The same argument with matrices gives c.e.-completeness for isomorphism of finitely presented modules over $R\otimes_{\Z}\Lambda$. Indeed a module isomorphism gives an isomorphism of the square-zero extensions, since the action factors through $A$.

\section{A domain with prescribed conductor quotient}\label{sec:domain}

The conductor of a domain in its normalization is intrinsic. We construct a domain whose quotient by this ideal is $C_\omega$, keeping the dependence on $\gamma$ in just one equation.

We use a polynomial change of coordinates related to the graph construction in \cite{SY}. Suppose that $\Z[\mathbf X]/I$ and $\Z[\mathbf Y]/I'$ are isomorphic, with the same number of variables. Choose polynomial lifts $\mathbf Y=\mathbf f(\mathbf X)$ and $\mathbf X=\mathbf g(\mathbf Y)$ of mutually inverse maps. The two presentations of the graph give
\[
 (I,\mathbf Y-\mathbf f(\mathbf X))=(I',\mathbf X-\mathbf g(\mathbf Y)).
\]
Both sides are the kernel of the map from the common polynomial ring onto the identified quotient. Translations therefore carry $(I,\mathbf Y)$ to $(\mathbf X,I')$. The signed exchange $(x,y)\mapsto(y,-x)$ is the composition
\[
 (x,y)\longmapsto(x+y,y)\longmapsto(x+y,-x)\longmapsto(y,-x).
\]
Using this exchange in each pair, with the sign on the variables killed in the quotient, carries the second ideal to $(I'(\mathbf X),\mathbf Y)$.

Let $F=\Z[\mathbf X,\mathbf Y]$, where $\mathbf X$ presents $C_\omega$ and the equally long list $\mathbf Y$ maps to zero. Denote the kernel by $I_\omega$ and put
\[
 D_\omega=F+TI_\omega+T^2F[T]\ \subset F[T].
\]
Taking the coefficient of $T$ modulo $I_\omega$ gives the exact sequence of $F$-modules
\begin{equation}\label{eq:cond}
 0\longrightarrow D_\omega\longrightarrow F[T]\longrightarrow C_\omega
 \longrightarrow 0 .
\end{equation}
Flatness of $C_\omega$ over $\Z$ preserves this description after extension to any field. In particular $(D_\omega)_k$ is a domain. If $n\in K$, the translations for the graph of the isomorphism in Proposition~\ref{prop:ring} extend by $T\mapsto T$ and identify $D_{\omega_n}$ with $D_0$.

\begin{lemma}\label{lem:conductor}
Over a field $k$, the normalization of $(D_\omega)_k[\mathbf w]$ is $F_k[T,\mathbf w]$. The quotient of $(D_\omega)_k[\mathbf w]$ by its conductor is $(C_\omega)_k[\mathbf w]$.
\end{lemma}
\begin{proof}
The element $T=T^3/T^2$ belongs to the fraction field and is integral. Adjoining it gives the integrally closed polynomial ring. The extension is generated as a module by $1,T$. Thus $d$ belongs to the conductor precisely when $Td$ belongs to the subring. This says that the constant term of $d$ in $T$ belongs to the extended ideal $I_\omega$. Taking the constant term modulo this ideal gives the claimed quotient.
\end{proof}

To obtain the same list of relations for all $n$, replace $\gamma$ in \eqref{eq:one} by an indeterminate $T_0$. Denote the resulting ideal in $\mathcal F=F[T_0]$ by $\mathcal I$. Set
\[
 \mathcal C=\mathcal F/\mathcal I,\qquad
 \mathcal E=\mathcal F+T\mathcal I+T^2\mathcal F[T],\qquad
 \Delta=T_0-\gamma .
\]
The variables of $S$ occur among $\mathbf X$. The specialization $T_0\mapsto\gamma$ need not be flat.

\begin{lemma}\label{lem:special}
For $\omega=\epsilon_S(\gamma)$, evaluation induces an isomorphism $\mathcal E/\Delta\mathcal E\cong D_\omega$.
\end{lemma}
\begin{proof}
As an $S[T_0]$-module, $\mathcal C$ is isomorphic to $C_{\omega_*}[T_0]$. Indeed, in \eqref{eq:axes} the only varying quotient involves the graph of a map $f$. On the corresponding pair of vertices its quotient is identified with the target by $(v,w)\mapsto w-f(v)$, independently of the coefficients of $f$. All other summands are extended from $S$. Consequently $\Delta$ acts injectively on $\mathcal C$, by comparison of highest $T_0$-coefficients. Apply the coefficient map of \eqref{eq:cond} with $\mathcal F,\mathcal I$ in place of $F,I_\omega$. If $\Delta a\in\mathcal E$ for $a\in\mathcal F[T]$, injectivity gives $a\in\mathcal E$. The kernel of evaluation on $\mathcal E$ is therefore $\Delta\mathcal E$. Surjectivity follows by evaluating the generators of $\mathcal I$.
\end{proof}

For a finite generating list $f_j$ of $\mathcal I$, the algebra $\mathcal E$ is generated over $\mathcal F$ by $T^2,T^3,Tf_j$. Elimination of $T$ from the equations defining these generators gives a fixed finite presentation over $\Z$. Integral ideal and elimination computations are discussed in Section~\ref{sec:effective}. By Lemma~\ref{lem:special} we may take $\gamma-T_0$ as the first relation for $D_\omega$ and keep every other relation fixed.

\section{Smooth affine hypersurfaces}

A singular fiber of an invertible function will recover the conductor construction. Its nonregular locus has coordinate ring $(D_\omega)_k$ up to polynomial extension.

Take the presentation of $D_\omega$ with $a$ variables $\mathbf X$ and $b$ relations $\mathbf f$, ordered with $f_1=\gamma-T_0$. Adjoin $a$ variables $\mathbf Y$ killed by the relations $\mathbf Y=0$. Write $\mathbf x=(\mathbf X,\mathbf Y)$ and form the column of length $r=2(a+b)$
\[
 L=(\mathbf f(\mathbf X),\mathbf Y,0_{a+b})^t .
\]
We have $r\ge3$. For new variables $y_i$ and $z_{ij}$, $1\le i\le j\le r$, set
\[
 P_L=\sum_i L_i y_i+\sum_{i\le j}z_{ij}y_iy_j,\qquad
 Q_L=1+P_L,\qquad G_L=hQ_L-1 .
\]
There is only one term for each mixed product. In particular the construction requires no division by two.

\begin{lemma}\label{lem:translate}
An integral isomorphism of two algebras with presentations of the indicated sizes gives a product of elementary translations carrying $G_L$ to $G_{L'}$.
\end{lemma}
\begin{proof}
Apply the graph construction of Section~\ref{sec:domain} to the presentations. After translations in $\mathbf x$ the first halves $V,W$ of the two columns generate the same ideal. Write $W=AV$ and $V=BW$. Adding rows with polynomial coefficients and using the signed exchange gives
\[
 (V,0)\longmapsto(V,W)\longmapsto(0,W)\longmapsto(W,0).
\]
The first operation adds $AV$ to the second block. The next subtracts $BW$ from the first.

For the row addition $L_i\mapsto L_i+cL_j$ change $y_j$ to $y_j+cy_i$. This gives the desired linear part. In the quadratic part the induced change of coefficients is
\[
 z_{ii}\mapsto z_{ii}+cz_{ij}+c^2z_{jj},\qquad
 z_{ij}\mapsto z_{ij}+2cz_{jj},\qquad
 z_{ik}\mapsto z_{ik}+cz_{jk}\quad(k\ne i,j),
\]
where $z_{ji}=z_{ij}$ as an indexing convention. The change is triangular and its inverse is given by replacing $c$ by $-c$. Applying this inverse to the coefficient variables restores the quadratic part and leaves the linear part unchanged. All the translations fix $h$.
\end{proof}

\begin{lemma}\label{lem:fiber}
For every field $k$ and every finite list $\mathbf w$, the abstract ring
\[
 U_L=k[\mathbf x,\mathbf y,\mathbf z,\mathbf w,Q_L^{-1}]
\]
determines $(D_\omega)_k[\mathbf z,\mathbf w]$ up to abstract isomorphism.
\end{lemma}
\begin{proof}
The polynomial $Q_L$ is primitive and linear in the block $\mathbf z$, since its coefficients include the relatively prime elements $y_1^2,y_2^2$. It remains irreducible over every extension field. Unique factorization gives $U_L^\times=k^\times Q_L^{\Z}$. The constants are intrinsic. They consist of zero and the units $v$ for which $v-1$ is zero or a unit. Indeed $Q_L$ is transcendental over $k$, and $cQ_L^a-1$ cannot be a single Laurent monomial for $a\ne0$ and $c\in k^\times$.

A unit $v$ whose class generates $U_L^\times/k^\times$ has the form $cQ_L^{\pm1}$. The ideals $(v-1)$ are precisely $(Q_L-\lambda)$ with $\lambda\in k^\times$. Their quotients are
\[
 k[\mathbf x,\mathbf y,\mathbf z,\mathbf w]/(P_L-(\lambda-1)).
\]
If $\lambda\ne1$, some $y_i$ is nonzero at every prime of this quotient, and $z_{ii}$ can be eliminated locally. For $\lambda=1$, the same holds off $V(\mathbf y)$. On $V(\mathbf y)$ a partial derivative with respect to $y_i$ is a unit wherever $L_i$ is a unit. These points are regular, since a derivation of a local ring sends the square of the maximal ideal into that ideal.

At any prime containing all $y_i,L_i$, the polynomial $P_L$ lies in the square of the maximal ideal of the ambient regular local ring. The hypersurface then has embedding dimension one larger than its dimension. Its nonregular locus is therefore $V(\mathbf y,L)$. The quotient by $(\mathbf y,L)$ is the nonzero domain $(D_\omega)_k[\mathbf z,\mathbf w]$. Hence the ideal defines the reduced structure on this locus. This also distinguishes $(Q_L-1)$ as the unique ideal in the indicated family with nonregular quotient. Both operations are intrinsic to the ring.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:geo}]
Take $\mathbf a=(\mathbf x,\mathbf y,\mathbf z,h)$ and use $G_L$ for $\gamma=\xi_1^n,0$, respectively. Since $L_1=\gamma-T_0$, the difference is $hy_1\xi_1^n$. The equation $hQ_L=1$ identifies the hypersurface with a principal open set in affine space. Its complement $Q_L=0$ is geometrically integral by the primitive linear polynomial argument. At each point of the complement some $y_i$ is nonzero, so elimination of $z_{ii}$ proves smoothness.

For $n\in K$ the integral isomorphism $D_{\omega_n}\cong D_0$ gives the translations by Lemma~\ref{lem:translate}. Conversely any abstract isomorphism after polynomial extension identifies the reduced nonregular loci of Lemma~\ref{lem:fiber}. Taking the conductor quotients by Lemma~\ref{lem:conductor} gives an isomorphism of polynomial extensions of $(C_{\omega_n})_k$ and $(C_{\omega_*})_k$. Proposition~\ref{prop:ring} yields $n\in K$.
\end{proof}

\begin{corollary}
Over any fixed algebraically closed field there is no computable bound in $n$ for the degrees of a pair of inverse polynomial maps in the affirmative instances of Theorem~\ref{thm:geo}.
\end{corollary}
\begin{proof}
Given a degree bound, use indeterminates for the coefficients of both maps. Reduce the defining equations and the two composition identities modulo the respective defining polynomials by division with a fixed monomial order. Vanishing of all remainder coefficients is a finite system over the prime field. By the Nullstellensatz, existence over the algebraically closed field is decidable by testing membership of $1$ in its ideal. A computable bound would decide $K$.
\end{proof}

\section{The DG comparisons}

For a graded-commutative DG algebra $A$, let $q(A)$ be the quotient by the differential ideal generated by all homogeneous elements of nonzero degree. It represents maps to ordinary algebras placed in degree zero. In an independent pair $da=b$, every such map kills $b$ and can be nonzero on $a$ only for $|a|=0$. Thus stabilization either leaves $q(A)$ unchanged or adjoins a polynomial variable.

This distinction matters in characteristic $p>0$. For $|a|=0$ the element $a^p$ is a nonconstant degree-zero cohomology class of the free pair. We will use $q(A)$ for stabilized comparisons without assuming that stabilization preserves cohomology.

The compact objects of $\D(A)$ are precisely $\Perf(A)$ \cite[Proposition 22.36.4]{Stacks}. An equivalence of unbounded categories preserves coproducts by their universal property, hence restricts to the compact objects. A quasi-isomorphism induces both equivalences by extension of scalars \cite[Lemma 22.37.1]{Stacks}.

\begin{lemma}\label{lem:center}
For a graded-commutative DG algebra $A$ in arbitrary degrees, $\Perf(A)$ determines the abstract ring $H^0(A)_{\red}$.
\end{lemma}
\begin{proof}
On a small skeleton take the ring $Z$ of natural endomorphisms of the identity commuting with suspension. Its elements commute by naturality. Evaluation at $A$ gives a surjection $Z\to H^0(A)$, since multiplication by a degree-zero cocycle acts naturally on DG modules and on their derived category.

For $\alpha\in Z$, the objects on which $\alpha$ acts nilpotently form a thick subcategory. Only closure under triangles needs verification. In a triangle $L\to M\to N\to L[1]$, suppose $\alpha_L^a=\alpha_N^b=0$. Then $\alpha_M^a$ factors through $M\to N$ by exactness. Precomposition with $\alpha_M^b$ kills this factorization by naturality. Thus $\alpha_M^{a+b}=0$. Since $A$ generates, the inverse image of the nilradical is exactly the ideal of operations nilpotent on each object. Taking the quotient gives the required intrinsic ring.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $E_i=R[\mathbf a]/(G_i)$. Under either convention $A_i^{-1}=R[\mathbf a]e$, so $q(A_i)=H^0(A_i)=E_i$. These are domains, since $E_i$ is a localization of a polynomial ring. In the strict convention the complex is multiplication by $G_i$ from degree $-1$ to degree zero. This map is injective.

For $n\in K$ the translations of Theorem~\ref{thm:geo} extend by fixing $e$ and give a tame isomorphism, hence every comparison in the statement. Conversely stable tame isomorphism identifies polynomial extensions of the $E_i$ by the description of $q$. A zigzag or common source identifies $H^0$. Either categorical equivalence identifies the same rings by Lemma~\ref{lem:center}. For $R=\Z$ tensor the resulting ring isomorphism with $\Q$. In each case Theorem~\ref{thm:geo} gives $n\in K$.
\end{proof}

\begin{proposition}
All six reductions of Theorem~\ref{thm:main} can be made with generator degrees $-2,-1,2$ alone.
\end{proposition}
\begin{proof}
Replace the variables of $G_i$ by closed degree-two generators $\mathbf X$, and add closed $u,v$ of degrees $2,-2$. Use two generators $\eps,e$ of degree $-1$ with
\[
 d\eps=uv-1,\qquad de=G_i(v\mathbf X).
\]
A translation $a_j\mapsto a_j+g$ lifts to $X_j\mapsto X_j+u g(v\mathbf X)$. The lifted product carries $G_n(v\mathbf X)$ to $G_*(v\mathbf X)+(uv-1)b$ for a degree-zero polynomial $b$ in the closed generators. Sending $e$ to $e+b\eps$ completes the tame isomorphism.

Over a field the two equations are a regular sequence. Modulo $uv-1$ the variables $vX_j$ are independent coordinates over $k[u^{\pm1}]$. In the strict case the Koszul complex therefore has cohomology $E_i[u^{\pm1}]$. Under the sign rule alone in characteristic two the squares $\eps^2,e^2$ are polynomial cycles. Over the ring including these squares the square-free basis $1,\eps,e,\eps e$ gives the same Koszul computation. Hence $H^0=E_i[u\eps^2,ue^2]$ in this case and $H^0=E_i$ otherwise. The rings are reduced, so Lemma~\ref{lem:center} and Theorem~\ref{thm:geo} apply. Over $\Z$ one can rationalize the ring comparison since localization commutes with cohomology and reduction.

For stabilization take the graded quotient by all odd homogeneous elements and their differentials. On these inputs it gives $E_i[u^{\pm1}]$. A new pair contributes nothing if its first member is odd and one even polynomial variable otherwise. Over a field, units of the resulting ring are $cu^j$ with $c\in E_i^\times$, by comparison of extreme Laurent exponents. A graded isomorphism must send $u$ to $cu$. Taking the quotients by $u-1$ and its image gives an abstract isomorphism of polynomial extensions of the $E_i$. Over $\Z$ apply the same argument after tensoring with $\Q$. Theorem~\ref{thm:geo} finishes the proof.
\end{proof}

\section{Stable tame isomorphism of acyclic algebras}\label{sec:acyclic}

If $dt=1$, both $H^0$ and the ordinary quotient $q$ vanish. We recover the hypersurface ideal from the differential in this case.

\begin{proposition}
Acyclicity of a finite free presentation is decidable over $\Z$ and every computable field, under either convention.
\end{proposition}
\begin{proof}
A unital DG algebra is acyclic precisely when $dc=1$ for some $c$ of degree $-1$, since $d(ca)=a$ for every cycle $a$. For a related criterion using the characteristic algebra see \cite[Proposition 1.3]{DR}.

In the strict case write the algebra as $R[\mathbf x]\otimes\bigwedge(\theta_1,\ldots,\theta_s)$ with $\mathbf x$ even and the $\theta_j$ odd. Put $N=(\theta_1,\ldots,\theta_s)$ and $g_j=d\theta_j\bmod N$. Reducing $dc=1$ modulo $N$ shows $1\in(g_1,\ldots,g_s)$, since $dx_i\in N$. Conversely, choose homogeneous coefficients with $\sum a_jg_j=1$ and $|a_j|=-1-|\theta_j|$. Then $b=\sum a_j\theta_j$ satisfies $db=1+\nu$ with $\nu\in N$. Since $N^{s+1}=0$, the closed element $db$ is invertible and $d(b(db)^{-1})=1$.

Under the sign rule alone in characteristic two the algebra is polynomial on all generators $z_i$. The necessary condition $1\in(dz_i:i)$ suffices. Squaring $1=\sum a_i dz_i$ gives $1=d(\sum a_i^2 z_i dz_i)$, and we can take the degree $-1$ component of the primitive.

Over $\Z$ with the sign rule alone, let $J$ be the ideal of the odd generator squares. It is differential and $2J=0$. Acyclicity implies acyclicity modulo $J$ and modulo $2$. Conversely, lift primitives of the unit from these two quotients to $h,z$ with $dh=1+j$, $j\in J$, and $dz=1+2a$. Since $2da=0$, we have
\[
 d(z-2ha)=1+2a-2(1+j)a+2h\,da=1.
\]
The two quotient tests reduce to the preceding polynomial ideal computations.
\end{proof}

A primitive of the unit thus settles acyclicity. To distinguish tame isomorphism classes we retain the differential on the free coordinates. For homogeneous free coordinates $z_i$ let $\partial_i$ be the left graded derivative with $\partial_i z_j=\delta_{ij}$. The coordinate divergence of the odd derivation $d$ is
\[
 \delta(d)=\sum_i\partial_i(dz_i).
\]
We need its value as a polynomial. For background on the divergence of odd vector fields see \cite{Bruce}.

\begin{lemma}\label{lem:div}
If $\phi$ is a tame change of coordinates, then
$\delta(\phi d\phi^{-1})=\phi(\delta(d))$. An independent pair leaves the divergence unchanged.
\end{lemma}
\begin{proof}
A scalar factor cancels with its inverse in the derivative. A permutation renames the summands. For $y_k=z_k+P$ with $P$ independent of $z_k$, take $y_i=z_i$ for $i\ne k$. The chain rule gives
\[
 \partial_{y_k}=\partial_k,\qquad
 \partial_{y_i}=\partial_i-(\partial_iP)\partial_k\quad(i\ne k).
\]
Writing $q_i=dz_i$, we have $dP=\sum_{i\ne k}q_i\partial_iP$. The difference of the two expressions for divergence in the same algebra is
\[
 \sum_{i\ne k}\big((\partial_kq_i)(\partial_iP)-(\partial_iP)(\partial_kq_i)\big)=0.
\]
Indeed the two factors have opposite parities. An independent pair contributes $\partial_a b+\partial_b0=0$.
\end{proof}

For a polynomial $G$ in closed degree-zero variables $\mathbf a$, adjoin $z,t,\theta$ of degrees $0,-1,1$, respectively. Denote by $B(G)$ the free algebra with
\begin{equation}\label{eq:acyc}
 dt=1,\qquad dz=zG\theta,\qquad d\theta=-G\theta^2 .
\end{equation}
In the strict convention $d\theta=0$. The extra term in \eqref{eq:acyc} allows the same construction under the sign rule alone. Indeed $d(\theta^2)=0$ and $d^2z=zG^2\theta^2-zG^2\theta^2=0$. Both conventions give $\delta(d)=G\theta$, since $\partial_\theta(\theta^2)=0$.

\begin{proof}[Proof of Theorem~\ref{thm:acyclic}]
Take $B(G_n),B(G_*)$. Positive instances lift by the translations of Theorem~\ref{thm:geo}. In any stabilization let $N$ be the ideal generated by all homogeneous elements of odd degree, considered in the underlying algebra. This graded ideal is intrinsic, even when odd squares are nonzero. This is an algebra quotient only, since $dt=1$. The quotient by $N$ is the polynomial ring on the even generators, and $N/N^2$ is free over it on the odd generators. Both statements follow by retaining monomials with zero or one odd factor.

For a vector in a free module the ideal generated by its coordinates is the image of evaluation at that vector on the dual module. It is therefore carried to the corresponding ideal under any semilinear isomorphism. Apply this to $\delta(d)\bmod N^2$. By Lemma~\ref{lem:div}, a stabilized tame isomorphism carries the extended ideal $(G_n)$ onto $(G_*)$ in the polynomial rings on even variables. Passing to the quotient gives an isomorphism of polynomial extensions of the hypersurface rings. Theorem~\ref{thm:geo} implies $n\in K$, after rationalization if necessary.

In the strict case $d(tG\theta)=G\theta$ and $(tG\theta)^2=0$. Consequently $(1-tG\theta)z$ is closed and $1-tG\theta$ has inverse $1+tG\theta$. This change of free generators identifies every $B(G)$ with $B(0)$ as a DG algebra. The factor of $z$ is a nonconstant unit, which explains why this change need not be tame.

For the upper bounds, enumerate the stabilizing pairs on both sides and the words in elementary changes, with inverses for their scalar coefficients. For tame isomorphism take the lists of pairs to be empty. It remains to check the chain identity on generators. Over $\Z$ with the sign rule alone, ordered monomials containing a repeated odd factor have coefficients modulo two. The remaining coefficients are integral, since reordering a fixed monomial permits both signs precisely in the former case. Thus all the checks are effective.
\end{proof}

A map of free DG algebras is also specified by finitely many polynomials. The chain identities can be checked on generators. It remains to ask whether one can certify that the induced map on cohomology is an isomorphism.

\section{Euler operators and nonnegative integer roots}\label{sec:euler}

Over $\Z$ and in characteristic zero we construct split surjections $\pi_r\colon V_r\to C$ onto a fixed DG algebra. The kernel is acyclic precisely when $r\notin K$. Thus the set of indices for which $\pi_r$ is a quasi-isomorphism is not c.e.

By the Davis--Putnam--Robinson--Matiyasevich theorem \cite{Mat}, choose a polynomial $P\in\Z[a,t_1,\ldots,t_{m-1}]$ such that, on putting $f_r(\mathbf t)=P(r,t_1,\ldots,t_{m-1})$, we have
\[
 r\in K\quad\Longleftrightarrow\quad
 f_r(\mathbf b)=0\quad\text{for some }\mathbf b\in\N^m .
\]
The polynomial $f_r$ is independent of $t_m$. Hence a single root gives infinitely many roots.

The Euler operators $x_i\partial_{x_i}$ have joint eigenvalues $\mathbf b$ on the monomials $x^{\mathbf b}$. Abramov and Petkov\v{s}ek \cite{AP} use this observation for polynomial solutions of differential equations. Here the differential must be a derivation. We introduce exterior generators so that on the summand of weight $\mathbf b$ the Koszul differential imposes $t_i=b_i$.

First let $k$ be a characteristic-zero field and set $S=k[t_1,\ldots,t_m]$. Use the strict algebras
\[
 C=S[x_1,\ldots,x_m,z]\otimes\bigwedge(\theta_1,\ldots,\theta_m,\eta),
 \qquad V_r=C\otimes\bigwedge(y).
\]
Polynomial generators have degree zero and exterior generators degree one. Define
\begin{equation}\label{eq:euler}
\begin{aligned}
 dt_i&=d\theta_i=d\eta=0,\qquad dx_i=x_i\theta_i,\qquad dz=\eta,\\
 dy&=\alpha_r y,\qquad \alpha_r=f_r(\mathbf t)\eta-\sum_i t_i\theta_i .
\end{aligned}
\end{equation}
Since $d\alpha_r=\alpha_r^2=0$, we have $d^2=0$. The projection $\pi_r\colon V_r\to C$ killing $y$ splits, and its kernel $I_r=Cy$ has square zero.

The differential preserves each monomial weight $\mathbf b\in\N^m$ in $\mathbf x$. On the summand $x^{\mathbf b}$ of $C$ it acts on the remaining factors by
\[
 \sum_i b_i\theta_i\wedge{}+\eta\wedge\partial_z .
\]
For $b_i>0$ contraction with the dual of $\theta_i$, divided by $b_i$, is a contracting homotopy. At weight zero $\partial_z$ is onto with kernel $S$, by integration on $S[z]$. Hence
\begin{equation}\label{eq:base}
 H^*(C)=S\otimes\bigwedge(\theta_1,\ldots,\theta_m).
\end{equation}

\begin{lemma}\label{lem:root}
The only possibly nonzero cohomology of $I_r$ is
\[
 H^{m+1}(I_r)=\bigoplus_{\mathbf b\in\N^m,\ f_r(\mathbf b)=0}
 S/(t_1-b_1,\ldots,t_m-b_m).
\]
\end{lemma}
\begin{proof}
Writing $y$ on the right gives $d(\beta y)=(d\beta+\alpha_r\beta)y$. Before the shift by $|y|$, the differential at weight $\mathbf b$ is
\[
 \sum_i(b_i-t_i)\theta_i\wedge{}+\eta\wedge(\partial_z+f_r(\mathbf t)).
\]
Compute first the cochain Koszul cohomology for the regular sequence $b_i-t_i$ over $S[z]$. Only the column in degree $m$ survives, with coefficient ring $k[z]$. The two exterior degrees in $\eta$ give a bounded bicomplex. The remaining differential is $\partial_z+c$ up to sign, with $c=f_r(\mathbf b)$. For $c\ne0$ its inverse on a polynomial $g$ of degree at most $D$ is
\[
 (\partial_z+c)^{-1}g=\sum_{j=0}^{D}(-1)^j c^{-j-1}\partial_z^jg .
\]
For $c=0$ the kernel consists of constants and the cokernel vanishes. Restoring $y$ and taking the direct sum over weights proves the formula.
\end{proof}

By Lemma~\ref{lem:root}, the projection $\pi_r$ is a quasi-isomorphism if $r\notin K$. If $r\in K$, then $H^{m+1}(V_r)\ne0$ whereas $H^{m+1}(C)=0$. This rules out any zigzag of quasi-isomorphisms.

An equivalence of perfect categories need not take the regular module to the regular module. We therefore compare the endomorphism rings of perfect objects. To include the integral case, we allow rationalization of these rings. Write $L=\Z$ or $\Q$, and $\Hom_L(X,Y)=\Hom(X,Y)\otimes_{\Z}L$ in an additive category.

\begin{lemma}\label{lem:noeth}
Let $C$ be graded-commutative and let $S\subset H^0(C)\otimes_{\Z}L$ be a commutative Noetherian subring. If every $H^j(C)\otimes_{\Z}L$ is finite over $S$, then $\End_{\D(C)}(T)\otimes_{\Z}L$ is left and right Noetherian for every perfect $T$.
\end{lemma}
\begin{proof}
Degree-zero cocycles act centrally on modules, and boundaries act by null-homotopic maps. This gives a central action of $S$ on the localized morphism groups. For $X=C$ the groups $\Hom_L(X,Y[j])$ are finite over $S$ first for $Y=C$, then for every perfect $Y$ by the long exact sequence and closure under retracts. Flatness of $L$ preserves exactness. Applying the same argument in $X$ proves finiteness for every pair of perfect objects. Each one-sided ideal of the endomorphism ring is an $S$-submodule of a finite module over a Noetherian ring, hence is finitely generated.
\end{proof}

For a DG algebra $B$ and $d_0>0$, suppose $H^{-d_0}(B)\otimes_{\Z}L=0$. Write $S_B=H^0(B)\otimes_{\Z}L$ and $M_B=H^{d_0}(B)\otimes_{\Z}L$. Then
\begin{equation}\label{eq:matrix}
 \End_{\D(B)}(B\oplus B[d_0])\otimes_{\Z}L
 \cong \begin{pmatrix}S_B&0\\M_B&S_B\end{pmatrix}.
\end{equation}
For graded-commutative $B$ the two actions of $S_B$ on $M_B$ agree. If $M_B$ is not finitely generated over $S_B$, the off-diagonal ideal is not finitely generated on either side. An additive equivalence preserves the ring on the left up to isomorphism, also for $L=\Q$.

Take $B=V_r$, $d_0=m+1$ and $L=\Z$. If $r\in K$, Lemma~\ref{lem:root} expresses $M_B$ as a direct sum of infinitely many nonzero $S$-modules. A finite set of elements has support in only finitely many summands. Thus \eqref{eq:matrix} is not Noetherian. By \eqref{eq:base} and Lemma~\ref{lem:noeth}, every perfect object over $C$ has Noetherian endomorphism ring. This excludes equivalence of either the perfect or the unbounded derived categories.

Over $\Z$ division by nonzero weights and integration of polynomials need not be possible. We realize rationalization of the ideal by adjoining only two generators to the base. Use the factor
\[
 J_0=\Z[s]\otimes\bigwedge(\phi),\qquad |s|=0,\quad|\phi|=1,\quad
 ds=s^2\phi,\quad d\phi=0.
\]
Let $C_{\Z}$ be the algebra of \eqref{eq:euler} without $y$, over $\Z$ and tensored with $J_0$. Put $V_r^{\Z}=C_{\Z}\otimes\bigwedge(y)$ and take
\[
 dy=\left(f_r(\mathbf t)\eta+(s-1)\phi-\sum_i t_i\theta_i\right)y .
\]
The coefficient is closed and has square zero. Acting on $g(s)y$, the $\phi$-part of the differential is $(s^2g'+(s-1)g)\phi y$. Hence the additional factor in the complex $C_{\Z}y$ is
\[
 F=[\Z[s]\xrightarrow{\,T\,}\Z[s]],\qquad
 T(g)=s^2g'+(s-1)g,\qquad T(s^j)=(j+1)s^{j+1}-s^j
\]
in degrees $0,1$. The leading coefficient proves injectivity. Mapping $s^j$ to $1/j!$ identifies the cokernel with $\Q$. Indeed the relations on the first $D+1$ basis vectors leave a free group on $s^D$, with transition map multiplication by $D+1$. The union of the groups $(1/D!)\Z$ is $\Q$.

At each weight the other complex is bounded and free over $\Z$. Tensoring it with the quasi-isomorphism from $F$ to $\Q$ in degree one therefore preserves cohomology. By Lemma~\ref{lem:root}, $C_{\Z}y$ has cohomology only in degree $m+2$, with one copy of $\Q$ for each root. In particular the quotient map is an integral quasi-isomorphism in the absence of roots.

For the converse,
\[
 H^*(C_{\Z})\otimes\Q=
 \Q[\mathbf t]\otimes\bigwedge(\theta_1,\ldots,\theta_m)
 \otimes\big(\Q\oplus\Q\,[\phi]\oplus\Q\,[s\phi]\big),
\]
where the last two summands denote the spans of the indicated degree-one classes. Indeed the image of $s^2\partial_s$ over $\Q$ is $s^2\Q[s]$. Thus the rationalized target vanishes above degree $m+1$. If $r\in K$, the rational cohomology of $V_r^{\Z}$ in degree $m+2$ is an infinite direct sum of root summands, each preserved by $\Q[\mathbf t]$. Apply \eqref{eq:matrix} with $B=V_r^{\Z}$, $d_0=m+2$ and $L=\Q$. Lemma~\ref{lem:noeth} for $C_{\Z}$ again excludes both categorical equivalences.

For the sign rule alone over $\Z$, double the right sides of the differential formulas on all old generators in both integral presentations. Add $a,b$ of degrees $0,-1$ to both, with $da=0$ and $db=2a-1$. The squared differentials on $x_i,s$ are $4x_i\theta_i^2,8s^3\phi^2$, both zero. For the doubled coefficient $\beta_r$ of $y$ one has $d\beta_r=4s^2\phi^2=0$ and $\beta_r^2=0$. Multiplication by $2$ is invertible on cohomology since $[2a]=1$. Localization at $2$ is consequently a quasi-isomorphism. There the odd squares vanish, the pair $a,b$ resolves $a=1/2$, and replacing $\theta_i,\eta,\phi$ by $2\theta_i,2\eta,2\phi$ recovers the strict formulas over $\Z[1/2]$. The cokernel of $T$ is still $\Q$, so the quotient is a quasi-isomorphism exactly when $r\notin K$. If $r\in K$, rationalized endomorphism rings again exclude both categorical equivalences.

\section{Quasi-isomorphism and derived equivalence to a fixed target}

Let $R$ be $\Z$ or a computable field of characteristic zero. The algebras $A_n$ of Theorem~\ref{thm:main} detect membership in $K$, whereas the projections $\pi_r\colon V_r\to C$ of Section~\ref{sec:euler} detect membership in its complement. Over $\Z$ we use the integral projection for the chosen sign convention. With disjoint sets of generators, put
\begin{equation}\label{eq:combined}
 X_{n,r}=A_n\otimes_R V_r,\qquad Y=A_*\otimes_R C .
\end{equation}
Both algebras are free as graded-commutative algebras. To recover $n\in K$ from a comparison with $Y$, we must distinguish the degree-zero rings without assuming that the comparison respects the tensor factors.

Put $k=R$ over a field and $k=\Q$ over $\Z$. Write $H_k^*(B)=H^*(B)\otimes_R k$ and
\[
 R_i=E_{i,k}[t_1,\ldots,t_m],\qquad
 E_{i,k}=k[\mathbf a]/(G_i)\qquad(i=n,*) .
\]
Let $d_0=m+1$ over a field and $d_0=m+2$ over $\Z$. Over $k$ the one-equation factor resolves its ordinary quotient. The K\"unneth formula and the weight decomposition of Section~\ref{sec:euler} give
\begin{equation}\label{eq:mixH}
\begin{aligned}
 H_k^*(Y)&=E_{*,k}\otimes_k H_k^*(C),\\
 H_k^*(X_{n,r})&=(E_{n,k}\otimes_k H_k^*(C))\oplus J_{n,r},\\
 J_{n,r}&=\bigoplus_{\mathbf b\in\N^m,\ f_r(\mathbf b)=0}
 R_n/(t_1-b_1,\ldots,t_m-b_m).
\end{aligned}
\end{equation}
Here $J_{n,r}$ is a square-zero ideal in degree $d_0$. The algebra $H_k^*(C)$ is finite over its degree-zero part $k[\mathbf t]$ and vanishes outside $[0,d_0-1]$.

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Suppose $n\in K$ and $r\notin K$. Tensor a tame isomorphism $A_n\to A_*$ with $\pi_r$. The resulting map $X_{n,r}\to Y$ is a surjective quasi-isomorphism. Indeed, in the strict convention $A_*$ is a bounded complex of free $R$-modules, so tensoring with it preserves quasi-isomorphisms. Over $\Z$ with the sign rule alone, the closed element $2a$ represents the unit on both sides. It suffices to check the claim after inverting $2$, where the strict argument applies.

Conversely, each of the four comparisons gives an abstract ring isomorphism $R_n\cong R_*$. For quasi-isomorphisms take $H^0$ and rationalize in the integral case. For either categorical equivalence apply Lemma~\ref{lem:center}, since reduction commutes with localization and both degree-zero rings in \eqref{eq:mixH} are reduced. The variables $t_i$ need not be preserved. Theorem~\ref{thm:geo} applies to the polynomial extensions themselves and gives $n\in K$.

Suppose $r\in K$. Then $H_k^{d_0}(X_{n,r})=J_{n,r}\ne0$ and $H_k^{d_0}(Y)=0$, which excludes both comparisons by quasi-isomorphisms. For the categories, apply \eqref{eq:matrix} to $B=X_{n,r}$ with $L=\Z$ over a field and $L=\Q$ over $\Z$. Here $S_B=R_n$ and $M_B=J_{n,r}$. Each root contributes a copy of $E_{n,k}$ preserved by $R_n$. Since $f_r$ is independent of $t_m$, there are infinitely many such summands. Thus $J_{n,r}$ is not finitely generated over $R_n$, and the endomorphism ring in \eqref{eq:matrix} is not Noetherian. On the other hand, $H_k^*(Y)$ is finite over the Noetherian ring $R_*$. Lemma~\ref{lem:noeth} rules out either categorical equivalence.

Fixing $r\notin K$ gives the set $K$ of positive indices, while fixing $n\in K$ gives $\N\setminus K$. Hence neither the positive nor the negative instances for the fixed target $Y$ are c.e. The set of positive pairs is
\[
 (K\times\N)\setminus(\N\times K).
\]
Given c.e.\ sets $U,V$, let $a,b$ be computable many-one reductions of $U,V$ to $K$, respectively. Then $j\mapsto(a(j),b(j))$ reduces $U\setminus V$ to this set of pairs.

Finally, for the strict presentations $V_r,C$ of Section~\ref{sec:euler} all generators have degree zero or one, and each of the four comparisons holds precisely for $r\notin K$.
\end{proof}

\begin{corollary}\label{cor:period}
The fixed-target criterion of Theorem~\ref{thm:fixed} holds using only generators in degrees $-2,-1,1,2$.
\end{corollary}
\begin{proof}
If necessary, adjoin one more unused variable to the family $f_r$ so that $d_0$ is even. For either algebra $B$ in \eqref{eq:combined}, write $x_i$ for all its even generators, of degree zero, and $\theta_j$ for the odd ones. Replace $x_i$ by $X_i$ of degree two. Adjoin $u,v,\eps$ of degrees $2,-2,-1$, respectively, and set $g=uv$. Define a graded algebra map $\psi$ by $x_i\mapsto vX_i$, $\theta_j\mapsto\theta_j$. On the new free algebra $\widetilde B$ put
\[
 \partial u=\partial v=0,\qquad \partial\eps=g-1,\qquad
 \partial X_i=u\psi(dx_i),\qquad
 \partial\theta_j=g\psi(d\theta_j).
\]
Then $\partial\psi(b)=g\psi(db)$ on generators and hence on all elements. It follows that $\partial^2=0$. There is a surjective DG map
\[
 \widetilde B\longrightarrow B[u^{\pm1}],\qquad
 X_i\longmapsto ux_i,\quad v\longmapsto u^{-1},\quad
 \eps\longmapsto0,\quad\theta_j\longmapsto\theta_j .
\]
In the strict case the source is the cone of multiplication by $uv-1$ on the subalgebra without $\eps$. This multiplication is injective by comparison of highest polynomial degrees in $u,v$. Projection onto the cokernel is therefore a quasi-isomorphism. For the sign rule alone over $\Z$, use the old pair $db=2a-1$ to obtain
\[
 \partial\big(b-(2\psi(a)-1)\eps\big)=2\psi(a)-1 .
\]
Thus both source and target have $2$ invertible on cohomology. The cone argument after inverting $2$ suffices.

For a positive instance the surjective quasi-isomorphism $X_{n,r}\to Y$ extends over $u^{\pm1}$. Take the fiber product of $\widetilde X_{n,r}$ and $\widetilde Y$ over $Y[u^{\pm1}]$ along the two resulting surjective quasi-isomorphisms. Its projections have acyclic kernels. This gives a common source.

After extension to $k$, the reduced degree-zero cohomology rings of the new algebras are still $R_n,R_*$. Indeed, in \eqref{eq:mixH} tensored with $k[u^{\pm1}]$ the terms of positive original cohomological degree generate a nilpotent ideal by boundedness. The remaining degree-zero part has Laurent exponent zero. Thus Lemma~\ref{lem:center} and Theorem~\ref{thm:geo} still force $n\in K$. If $r\in K$, the ideal $J_{n,r}u^{-d_0/2}$ in degree zero is not finitely generated. The positive original degrees annihilate it, and the degree-zero scalars preserve its infinitely many summands. Every degree of $H_k^*(\widetilde Y)$ is finite over $R_*$, since only finitely many original degrees contribute. Apply Lemma~\ref{lem:noeth} to the target and use the regular module on the source side. The same failure of Noetherianity excludes an isomorphism on degree-zero cohomology.
\end{proof}

\section{Finite certificates for quasi-isomorphism}\label{sec:effective}

In Section~\ref{sec:euler} the projection $\pi_r$ is given explicitly, yet the indices for which it is a quasi-isomorphism do not form a c.e.\ set. In positive characteristic one can compute a finite presentation of cohomology and certify an inverse to the map induced on it.

We use kernels, images and membership with coefficients for finite modules over polynomial rings over a computable field or $\Z$. For the integral ideal membership problem see \cite{Asc}. We recall the module computation. In a fixed basis position a leading term can be canceled if its coefficient belongs to the ideal of coefficients of all leading terms whose monomials divide it. For each subset in a common position align the leading monomials at their least common multiple and take generators of the relations among their coefficients, by field elimination or Smith normal form. Reduce the resulting combinations and adjoin any nonzero remainders. Each adjunction strictly enlarges the leading term module, so the process terminates. When the remainders vanish, a cancellation at the largest monomial of any expression is a combination of the tested cancellations times monomials. Replacing it by their reductions lowers that monomial. This proves the membership criterion. Keeping expressions gives witnesses. Elimination in the graph of a map, with target positions first and the target relations included, computes kernels. The same method with a block order eliminates polynomial variables.

\begin{theorem}\label{thm:frob}
Over a computable field $k$ of characteristic $p>0$, under either convention, one can compute a finite presentation of the graded cohomology algebra of a finitely presented graded-commutative DG algebra. On free inputs the following problems are c.e.-complete.
\begin{enumerate}
\item Existence of a quasi-isomorphism in a specified direction.
\item Existence of a common source or a zigzag of quasi-isomorphisms through graded-commutative DG algebras finitely generated as graded algebras.
\item Isomorphism of graded cohomology algebras over $k$.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $P$ be a polynomial ring acting by $p$th powers of even generators. For the sign rule alone in characteristic two also use the squares of odd generators. These central elements are cycles of even degree. Before imposing relations the algebra is finite free over $P$, with exponents below $p$ in the polynomial variables and below two in the exterior variables. Multiplying a generating list of relations by this basis gives module relations. Conversely any ideal is finite over $P$ by Noetherianity. Thus finitely generated intermediate algebras admit finite presentations, and stability of their relations under the differential can be tested by membership.

The differential is $P$-linear. Computing its kernel and image gives a finite $P$-presentation of cohomology with homogeneous cycle representatives. One can take homogeneous components of the computed generators. Include the unit, identify it with $1$, and express every pairwise product by the module generators. These relations present the algebra, since every word reduces to a module combination and the module relations detect its vanishing.

Enumerate homogeneous images of the DG generators. For each map compute the induced images of the cohomology generators, including the variables of $P$. Certify an isomorphism by giving a graded inverse and checking both composites on generators. The inverse is a $k$-algebra map, so the chosen rings of powers at the two ends need not agree. Enumerating finite diagrams with such certificates gives the first two upper bounds. For the third, enumerate both maps on cohomology. The lower bounds follow from Theorem~\ref{thm:main}.
\end{proof}

\begin{lemma}\label{lem:support}
In the setting of Theorem~\ref{thm:frob} one can decide whether cohomology is bounded in both directions. If it is bounded, one can compute its degree support and a finite presentation of $H^0$.
\end{lemma}
\begin{proof}
Each variable $t$ of $P$ of nonzero degree must act nilpotently on bounded cohomology. This is equivalent to vanishing after adjoining $v$ with $tv=1$, since the module has a finite generating list. Test the vanishing by module membership and, in the affirmative case, find a killing power by search. If all the tests succeed, multiply the original homogeneous generators by all monomials in the nonzero-degree variables below their respective bounds. The resulting list generates over the polynomial ring $P_0$ on the variables of degree zero. Remove zero elements. Its degrees are exactly the support. Module relations over $P_0$ are obtained by elimination, or by reducing modulo the killing powers first. The degree-zero generators and their product relations give the required algebra presentation.
\end{proof}

The passage from a bounded comparison to an arbitrary zigzag uses two truncations. For any DG algebra $A$, write $A_{\le0}$ for the subalgebra with negative part unchanged, cycles in degree zero and zero positive part. For a nonpositive algebra $C$ write $C_{\ge-m}$ for the quotient by $C^{<-m}+dC^{-m-1}$. Nonpositivity makes this a differential ideal. The two operations preserve cohomology in $[-m,0]$.

\begin{proposition}
For strict presentations over a computable field of positive characteristic with cohomology supported in some $[-m,0]$, the commutative common-source and zigzag problems are c.e.-complete with unrestricted intermediate objects. The same holds over $\Z$ or any computable field if every generator has degree zero or negative odd degree.
\end{proposition}
\begin{proof}
In the second class the endpoints themselves are bounded in $[-m,0]$ for a computable $m$, by the exterior basis. Their components are finite over the polynomial algebra on degree-zero generators. Therefore $H^0$ is a finitely generated algebra and every $H^j$ is finite over it. In the positive-characteristic case Lemma~\ref{lem:support} gives the same finiteness and an effective common bound.

Take a witnessing diagram. Apply the nonpositive truncation at every vertex. At a resulting vertex $C$, any finite homogeneous list is contained in a finitely generated DG subalgebra $C'$ inducing cohomology isomorphisms in $[-m,0]$. Start with the list, its differentials and cycle representatives of algebra generators of $H^0(C)$. The degree-zero subalgebra $P$ is Noetherian and surjects onto $H^0(C)$. In each fixed degree the current subalgebra is finite over $P$ since only finitely many negative monomials occur. Descend from $j=0$ to $-m$. Adjoin cycles representing module generators of $H^j(C)$ where necessary. The kernel on $H^j$ is finite over $P$. Adjoin primitives in degree $j-1$ for representative cycles of a generating set of this kernel. No new degree-$j$ cochains arise from the primitives. Higher cohomology is unchanged. This proves the claim.

Process the vertices of the span or zigzag in an order respecting the arrows, including the images of previously chosen generators. In the bounded endpoint case keep the endpoints entire. Otherwise keep the maps from the chosen endpoint subalgebras to the original inputs. All selected arrows induce isomorphisms in the interval. Apply the quotient truncation at $-m$ to obtain finite presentations supported in $[-m,0]$. Indeed, after setting all monomials of lower degree to zero, each component is finite over the degree-zero polynomial algebra, so all remaining relations are finitely generated.

For bounded endpoints it suffices to enumerate these bounded diagrams, since the endpoints were unchanged. Compute cohomology degree by degree by module operations. Guess an inverse on $H^0$ with polynomial certificates and then test the induced maps on finite modules after transport along this inverse. For positive characteristic one may instead enumerate the finitely generated nonpositive diagram before quotient truncation, with its endpoint maps to the inputs. Theorem~\ref{thm:frob} computes cohomology, and one tests the maps modulo degrees below $-m$. In a nonpositive graded presentation this quotient only requires killing the finitely many minimal negative monomials below the bound.

Conversely any such interval diagram becomes a diagram of quasi-isomorphisms after quotient truncation. The maps to the inputs factor through their nonpositive subalgebras. For a zigzag use the inclusions and the truncation projections to return to the original endpoints. For a common source, pull the truncated span back along the two surjections from the nonpositive endpoint algebras to their truncations. The projection of this fiber product to the truncated source has kernel the direct sum of two acyclic kernels. This gives a common source for the original inputs. Theorem~\ref{thm:main} gives both lower bounds.
\end{proof}

For generator degrees zero and negative odd, Appendix~\ref{sec:assoc} gives the corresponding result for associative intermediates.

\begin{proposition}\label{prop:tri}
Let $R$ be a nonzero computable commutative $\Q$-algebra. Suppose the strict free generators can be ordered so that the differential of each uses only earlier generators. The commutative zigzag and common-source problems are c.e.-complete in arbitrary generator degrees.
\end{proposition}
\begin{proof}
A map from a triangular algebra lifts through a surjective quasi-isomorphism. Lift the generators in order. The differential error of an arbitrary lift is a cycle in the acyclic kernel, so subtract a primitive there.

For a quasi-isomorphism $X\to Y$ form $X\times_{Y,\mathrm{ev}_0}Y[t,dt]$ with $|t|=0$ and $d(t)=dt$. Projection to $X$ is a surjective quasi-isomorphism since integration from $0$ to $t$ contracts the kernel of evaluation at zero. Evaluation at one is surjective using $ty$ and is a quasi-isomorphism by the constant path section. Lifting along this span at backward arrows gives a direct quasi-isomorphism $f:A\to B$ from a zigzag between triangular endpoints.

Apply the path construction to $f$ and lift the identity of $B$ through evaluation at one. Projection gives $g:B\to A$ with a polynomial homotopy $fg\simeq1_B$. Repeating for $g$ gives $h:A\to B$ with $gh\simeq1_A$. Conversely these three maps and two homotopies certify invertibility of $H^*(g)$, since the evaluations induce the same maps on cohomology by integration. All the data are finite polynomials subject to finitely many identities. For the lower bound the translations of Theorem~\ref{thm:geo} work over $R$. An isomorphism on $H^0$ of its one-equation presentations descends to any residue field.
\end{proof}

\section{Perfect categories and degree-zero cohomology}

The reduced degree-zero ring in Lemma~\ref{lem:center} sufficed to distinguish the hypersurfaces. For Theorem~\ref{thm:finite} we need to recover $H^0$ with its nilpotents. For nonpositive algebras the perfect category determines the entire cohomology ring. We use reduction to the ordinary ring $H^0$, as in the theory of tilting over commutative DG rings \cite{Yek}.

\begin{proposition}\label{prop:perfect}
If $A,B$ are graded-commutative DG algebras concentrated in nonpositive degrees and $\Perf(A)\simeq\Perf(B)$, then $H^*(A)\cong H^*(B)$ as abstract graded rings.
\end{proposition}
\begin{proof}
Let $P$ be the image of $A$. Then $B\in\thick(P)$. For $M=\mathbf R\Hom_B(P,P)$ we have
\[
 H^*(M)\cong H^*(A)
\]
by composition of shifted maps and the suspension isomorphism of the equivalence. Thus $H^{>0}(M)=0$ and $H^0(M)$ is commutative. Since $P$ is perfect, $M$ is the derived tensor product of the dual of $P$ with $P$ and is perfect. For any ordinary algebra $L$ over $R_0=H^0(B)$, with $L$ commutative, put $P_L=L\tor_B P$. The natural map
\[
 L\tor_B M\longrightarrow\mathbf R\Hom_L(P_L,P_L)
\]
is an isomorphism and carries the scalar action to the scalar action. This follows from compatibility of the evaluation pairing with base change, first on the free module and then by thick closure.

If $H^{>d}(U)=0$ for a DG $B$-module $U$, then
\begin{equation}\label{eq:top}
 H^{>d}(L\tor_B U)=0,\qquad
 H^d(L\tor_B U)=L\otimes_{R_0}H^d(U).
\end{equation}
Indeed choose a semifree resolution with generators in degrees at most $d$. Start with representatives of cohomology generators and successively adjoin primitives to kill kernel classes. Taking the union gives a resolution with this bound by nonpositivity. The top degree relations come from $dB^{-1}$ on top generators and the differentials of generators of degree $d-1$. Tensoring this presentation with $L$ proves \eqref{eq:top}. In particular reduction to $R_0$ detects vanishing of modules bounded above in cohomology, by considering their highest nonzero degree.

For any residue field $L$ of $R_0$ the complex $P_L$ is nonzero since $L\in\thick(P_L)$. By \eqref{eq:top} for $M$ it has no positive self-maps and its degree-zero endomorphism ring is commutative. Over a field, two distinct cohomological degrees give a positive self-map. Dimension greater than one in a single degree gives a noncommutative matrix ring. Thus $P_L$ is a shift of $L$.

The cone of the scalar map $B\to M$ becomes zero at every residue field. Its reduction to $R_0$ is a perfect complex and therefore zero. Indeed locally one cancels all unit entries of a bounded finite free representative. The remaining differential vanishes modulo the maximal ideal, so acyclicity there leaves no generators. The cone over $B$ is bounded above in cohomology by perfectness. Formula~\eqref{eq:top} detects its vanishing. The scalar map therefore induces an isomorphism of graded rings $H^*(B)\cong H^*(M)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Lemma~\ref{lem:support} decides the condition on cohomology. Each endpoint $A$ then admits quasi-isomorphisms
\[
 A\longleftarrow A_{\le0}\longrightarrow H^0(A)
\]
with the second map surjective. A $k$-algebra isomorphism in degree zero gives a common source by taking the fiber product of the two surjections. Such an isomorphism is necessary even for an associative zigzag. By Proposition~\ref{prop:perfect} applied to the ordinary rings, either categorical equivalence is equivalent to abstract ring isomorphism in degree zero. Sufficiency follows by transport of modules.

The presentations of $H^0$ are computable. To enumerate abstract ring isomorphisms, present the finite coefficient field by its addition and multiplication tables over the prime field. To enumerate $k$-algebra isomorphisms fix the coefficients. For tame and stable tame isomorphism use finite words as in Section~\ref{sec:acyclic}. The strict inputs of Theorem~\ref{thm:main} belong to this class and yield all the lower bounds.
\end{proof}

\begin{corollary}
Over $\Z$ or a fixed finite field all six problems are c.e.-complete on the entire class
\[
 R[\mathbf x]\otimes\bigwedge(e),\qquad
 |\mathbf x|=0,\quad |e|=-1,\quad d\mathbf x=0,\quad de=f(\mathbf x),
\]
including $f=0$ and unit equations.
\end{corollary}
\begin{proof}
For $f\ne0$ projection onto the ordinary quotient is a quasi-isomorphism. For $f=0$ the differential vanishes and $H^{-1}\ne0$. Proposition~\ref{prop:perfect} separates the cases for either categorical comparison. In the zero case every isomorphism of polynomial rings extends by fixing $e$. The comparison in each case reduces to the corresponding ordinary ring or algebra isomorphism for the homological problems. The tame upper bounds and all lower bounds follow as before.
\end{proof}

\appendix
\section{Quadratic forms over polynomial rings}

The module of Section~\ref{sec:ring} can be recovered from the polar form of a quadratic polynomial on one special fiber.

\begin{theorem}\label{thm:forms}
For every nonzero computable commutative ring $R$, linear equivalence to a fixed quadratic form over $(R\otimes_{\Z}\Lambda)[Z]$ is c.e.-complete. The forms can be chosen of a fixed rank $2d$, differing from the target by one monomial, with polar determinant $(-1)^dZ^{2d}$. They are hyperbolic after inverting $Z$.
\end{theorem}
\begin{proof}
Use the matrices $P$ of the presentations of $N_\omega$ over $\Lambda$ in Proposition~\ref{prop:ring}, of size $a\times c$ with one column per relation. Define
\[
 D_P=\operatorname{diag}(P,I_a),\qquad H_P=[\,D_P\ \ 0\,],
\]
with the zero block of the same size as $D_P$. The cokernel is unchanged.

If two cokernels are isomorphic, present their common value by maps $p,p'$ from $E=\Lambda^a$. Lift through these surjections to obtain $pL=p'$ and $p'L'=p$. The kernel of $(u,v)\mapsto p(u)+p'(v)$ in $E\oplus E$ is carried to $\ker p\oplus E$ by $(u,v)\mapsto(u+Lv,v)$ and to $E\oplus\ker p'$ by $(u,v)\mapsto(u,v+L'u)$. After a row isomorphism and a block exchange the two matrices $D,D'$ have equal images. Write $D'=DA$, $D=D'B$. The column operations
\[
 [\,D\ \ 0\,]\longmapsto[\,D\ \ D'\,]\longmapsto[\,0\ \ D'\,]
 \longmapsto[\,D'\ \ 0\,]
\]
are invertible by block addition, subtraction and exchange. This proves equivalence of the padded matrices.

Write $H=H_P$. Take column vectors $x,y$ of lengths the row and column counts of $H$, let $v=\binom{x}{y}$ denote their concatenation, and let $w$ have the same length $d$ as $v$. Set
\[
 q_H(v,w)=x^tHy+Zv^tw .
\]
For $H'=UHV$ use $U^tx,Vy$ for $x,y$ and the inverse transpose of the resulting block map for $w$. This gives equivalence in every positive instance. Relation \eqref{eq:one} changes one coefficient by $X_i\xi_1^n$. In the polar matrix the lower right block is zero and both off-diagonal blocks are $ZI_d$. Exchanging the block rows gives the determinant. When $Z$ is invertible, the change $w\mapsto Zw+\binom{Hy}{0}$ in the hyperbolic form $v^tw$ gives $q_H$.

Conversely, pass to a residue field $k$ of $R$ and set $Z=0$. Over the factorial ring $D=k\otimes_\Z\Lambda$, the polar matrix has cokernel
\[
 \coker H\oplus\coker H^t\oplus D^d.
\]
Its torsion submodule is exactly $\coker H$. Indeed $f=X_1X_2$ and $g=X_3X_4$ kill $\coker H$ and are relatively prime. If an integral row $u$ is $\lambda H$ for a row $\lambda$ over the fraction field, choose columns $a_j,b_j$ with $Ha_j=fe_j$ and $Hb_j=ge_j$. Then $f\lambda_j=ua_j$ and $g\lambda_j=ub_j$ lie in $D$. A reduced denominator divides both $f$ and $g$, so $\lambda_j\in D$. This proves that $\coker H^t$ is torsion-free.

An equivalence acts on polar matrices by congruence, including in characteristic two. It thus identifies the modules $N_{\omega_n,k}$ and $N_{0,k}$, which identify the corresponding square-zero rings. Proposition~\ref{prop:ring} gives $n\in K$. Enumerating invertible matrices with their inverses proves the upper bound.
\end{proof}

The same polar matrices give c.e.-completeness for congruence and for left-right equivalence to a fixed symmetric matrix. Both preserve the cokernel at $Z=0$, and the integral positive instances are congruences. Over a field no such matrix is equivalent to a diagonal one. Each diagonal entry would be a unit times a power of $Z$ by the determinant, leaving a free cokernel at zero. The torsion summand contains a nonzero module, since $M$ contains the distinguished vertex $S$.

\section{Associative intermediate algebras}\label{sec:assoc}

We give a finite certificate for an associative zigzag between strict inputs with generators of degree zero or negative odd degree. The method is to resolve the monomial relations first and correct the differential by lower terms, as in \cite{DK}.

\begin{lemma}\label{lem:res}
For each such input $A$ over $\Z$ or a computable field there is a computable surjective quasi-isomorphism $\pi:F\to A$ from a free associative DG algebra with a well-ordered triangular list of nonpositive generators. The list in each degree is finite and computable.
\end{lemma}
\begin{proof}
Order the generators of $A$ as letters. Call a neighboring pair forbidden if it is decreasing or repeats an odd letter. The words without forbidden pairs are the ordered monomial basis. For each nonempty word $w=x_1\cdots x_r$ all of whose neighboring pairs are forbidden, take a generator $g_w$ with
\[
 |g_w|=\sum_i|x_i|+1-r,\qquad
 \pi(g_x)=x,\qquad \pi(g_w)=0\quad(r>1).
\]
The bound $r\le1-|g_w|$ gives the finite list. Associate to a product its concatenated word. Order words first by $-\sum|x_i|$, then by length, then lexicographically. This is a well-order compatible with concatenation. Differentiating a letter in $A$ decreases the first entry. Reordering a forbidden pair either lowers the word or gives zero.

At a fixed word take the leading differential
\[
 \partial_0 g_w=\sum_{w=uv}(-1)^{|g_u|}g_ug_v ,
\]
where both blocks are nonempty. The two ways of dividing into three blocks have opposite signs. A basis at a word consists of cuts into blocks. Every allowed adjacency must be cut and every forbidden adjacency may be cut. The differential adds one optional cut at a time. If there is an optional cut, fix the leftmost one and remove it with its incidence sign whenever present, taking zero otherwise. This is a contraction, since the terms involving any other cut cancel. With no optional cut the only basis element maps to the corresponding ordered monomial, including the empty word.

Inductively construct $\partial$ with leading part $\partial_0$. On smaller words the kernel of $\pi$ is acyclic. Explicitly the largest word of a kernel cycle cannot be ordered. Apply the contraction to the leading cycle. Its primitive contains a block of length at least two in every term and lies in the kernel. Subtract its full differential to lower the largest word. The well-order ensures termination. This argument applies on each initial segment where the differential is defined.

For a letter $x$ take as provisional value $b$ of $\partial g_x$ an ordered lift of $d_Ax$. For a longer word start with $b=\partial_0g_w$. Its image is zero except possibly for a decreasing pair of distinct letters. In that case subtract an ordered lift of the image. All factors have known differentials, and $\pi b=d_A\pi(g_w)$. Since $\partial_0^2=0$, the cycle $\partial b$ belongs to the kernel on strictly smaller words. Find a primitive $c$ in that kernel and set $\partial g_w=b-c$. Then $\partial^2g_w=0$ and the chain identity holds. The contraction argument proves acyclicity of the kernel on the enlarged segment and hence on the union. All recursive calls concern smaller words and use finite sums. This also proves computability.
\end{proof}

\begin{proposition}
Over $\Z$ or a computable field, existence of an associative common source and existence of an associative quasi-isomorphism zigzag are c.e.-complete on the inputs of Lemma~\ref{lem:res}.
\end{proposition}
\begin{proof}
For a zigzag from $A$ to $B$ start with $\pi:F\to A$. Compose at forward arrows. For a backward quasi-isomorphism $X\to Y$ freely adjoin to $X$ a pair $da_y=b_y$ for each homogeneous $y\in Y$, mapping to $y,dy$. Projection of the extension onto $X$ is a quasi-isomorphism. Its kernel is a direct sum of complexes $X\otimes V\otimes X\otimes\cdots\otimes V\otimes X$ with at least one copy of the contractible complex $V$ on the new pairs. The extended map to $Y$ is a surjective quasi-isomorphism. Lift the current map from $F$ by correcting the generators successively with primitives in the kernel, then project to $X$. This produces a quasi-isomorphism $F\to B$. Conversely such a map gives a common source.

Take a common degree bound $[-m,0]$ for the two endpoints. Specify images of the generators of $F$ in that interval and check the chain identities down to degree $-m-1$. All lower identities are automatic. Lift a computed list of cohomology generators of $A$ to cycles of $F$ by search, possible by surjectivity and acyclicity of the kernel. Their images in $B$ determine the map on cohomology via $\pi$. The module calculations of Section~\ref{sec:effective} certify its invertibility. This gives the upper bounds, and Theorem~\ref{thm:main} supplies the lower bounds.
\end{proof}

\end{document}